\documentclass[11pt]{amsart}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\numberwithin{equation}{section}
\title[One tracer and a random flow]{One diffusing tracer's path law determines the law of a bounded incompressible random flow on a torus}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\[3pt]\normalfont\small Nth Research Collective}
\date{December 27, 2026}
\hypersetup{pdfauthor={Ian D'Ambrosio},pdftitle={One diffusing tracer's path law determines the law of a bounded incompressible random flow on a torus}}
\begin{document}
\begin{abstract}
What can one tracer tell us about a random velocity field?
On a flat torus, fix a positive diffusivity, a starting point and a finite positive observation time.
The distribution of the continuous path determines the entire space-time law of a uniformly bounded incompressible field, up to null sets.
We reweight paths that wind around the torus in a short time to recover joint laws of circulations.
The result gives no statistical rate.
In dimension $d\ge2$, consider independent flow draws with independent uniform tracer starts.
Estimating mean dye dissipation to worst-case expected absolute error $\delta$ can require $\exp(c/\delta)$ draws with one continuous track each.
Two particles in each flow need only order $\delta^{-(8+d)/4}$ draws using their starts and finishes. This order is sharp.
For the $q$th moment, exactly $2q$ particles per draw are necessary and sufficient for a polynomial rate.
\end{abstract}
\maketitle

\section{A path law and a sample of paths}

Imagine releasing a particle from the same point in each of many
independent realizations of a flow. The particle follows the local
velocity plus Brownian motion. We never observe the velocity itself.
Even if we knew the probability of every path event, how could we
recover the dependence between velocities far apart at the same time?

The distinction between a path and its law matters here. Any two
bounded drifts give equivalent path measures from the same point.
One observed path cannot distinguish them with certainty. Yet even
after averaging over a random incompressible drift, the path measure
determines the entire mixing law. Theorem~\ref{oneflow} needs no
smoothness, stationarity or Gaussian hypothesis on the velocity.

Consider first a spatially constant velocity $u(t,x)=b(t)$ on the
unit torus. At a fixed time a contractible loop has zero circulation.
A loop once around the first coordinate has circulation $b_1(t)$.
For a spatially varying velocity, moving the loop across the torus
reveals averages along parallel lines. To see why these suffice,
consider the shear $(a(t)\cos(2\pi x_2),0)$ in two dimensions.
Horizontal loops at heights zero and $1/2$ give opposite values of
$a(t)$. In general, a winding perpendicular to a spatial frequency
preserves that Fourier mode of the velocity component along the winding.
Incompressibility removes exactly the missing longitudinal component.

Section~\ref{flow} shows how to obtain these data from the path law.
A change of measure sends the particle around a loop. Subtracting
the imposed motion leaves a path whose law differs little from the
original one. The remaining weight measures circulation. Several
short trips on one path yield mixed moments, which retain dependence
across locations and times. The construction uses very rare events.

\subsection{Finite samples}
We study a smooth nonconstant initial dye transported and diffused
for the same time at the same diffusivity as the tracers. In this
experiment the starts are independent uniform points. The target
is the mean decrease in half the squared $L^2$ norm of the dye.
Each draw supplies a new field. Only particles within a draw share it.

Theorem~\ref{oneflow} gives no statistical rate.
With one continuous track per draw, the worst-case expected absolute
error tends to zero but cannot decay faster than $c/\log n$ in $n$
draws. This is a lower bound, not a matching rate. Two particles
change the problem: their endpoint pairs estimate a squared norm
directly. Theorem~\ref{pairs} gives the sharp rate $n^{-4/(8+d)}$
for these data. Two constructions explain the gap. A single track
rarely visits two distant regions in a short time. A single endpoint
pair can also lose the time of a pulse exactly.

Theorem~\ref{hierarchy} characterizes which continuous functions of
dissipation have expectations estimable at a polynomial rate. With
$b$ particles, they are precisely the polynomials of degree at most
$\lfloor b/2\rfloor$ on the attainable interval. Theorem~\ref{binary}
then asks how much endpoint information one must retain. A joint
yes-or-no test keeps the full rate for the mean. Separate tests
need a growing number of possible responses per particle.

\subsection{Related work}
Discrete models already illustrate how a path can identify a mixing
measure. Diaconis and Freedman~\cite{df} characterize mixtures of
Markov chains under recurrence and partial exchangeability.
Enriquez and Sabot~\cite{es} relate walks in independent site
environments to reinforced walks through mixed moments.
Adelman and Enriquez~\cite{ae} recover the environment distribution
from a typical infinite walk under hypotheses on the range and
returning directions. Here we use the distribution of a finite-time
path, with no independence assumptions across sites or times.

The use of closed paths recalls the role of curl in the work of
Roelly and Thieullen~\cite{rt} on bridges of a fixed diffusion.
Here repeated trips in a shrinking time interval reveal moments
under a mixture over different drifts.
Vandermeulen and Scott~\cite{vs} ask how many samples per group
identify a finite mixture. Our threshold concerns estimation at
a polynomial rate, not identification. An inverse logarithm also
appears in the lower bound of Nickl and Titi~\cite{nt}. They observe
noisy velocities to recover a fixed Navier--Stokes initial condition.

Borggaard, Glatt-Holtz and Krometis~\cite{bgk} study a fixed unknown
velocity using noisy concentration data. Our observations are trajectories
and the velocity itself varies between draws. Drivas and Eyink~\cite{de}
express scalar dissipation through a conditional variance along backward
trajectories. We use this identity for the lower bounds. The endpoint
estimators instead use independent forward trajectories.

\section{What a single path law determines}\label{flow}

Write $\T^d=\R^d/\Z^d$ with volume one. Fix $0<T<\infty$, $D>0$
and $0\le M<\infty$. Let $K_M$ consist of measurable velocities on
$[0,T]\times\T^d$ with $|u|\le M$, modulo space-time null sets.
Equip it with the weak star topology of $L^\infty$. This ball is
compact and metrizable since $L^1$ is separable. The condition
$\operatorname{div}_x u=0$ in distributions defines a closed subset
$K_M^0$. Write $\mathsf P$ for the spatial orthogonal projection
in $L^2$ onto divergence-free fields, including constants.

Draw $u$ from a probability measure $\mu$ on $K_M$. Given $u$, run
\begin{equation}\label{tracer}
 dY_t=u(t,Y_t)\,dt+\sqrt{2D}\,dW_t,\qquad Y_0\sim\nu,
\end{equation}
where $W$ is standard Brownian motion and $\nu$ is any fixed law,
including a point mass. Denote the conditional law on continuous
paths by $Q^u_{D,\nu}$ and the observed law by
$\mathcal T_{D,\nu}\mu=\int Q^u_{D,\nu}\,\mu(du)$.

\begin{theorem}\label{oneflow}
The observed law determines the joint law of $(\mathsf Pu,Y)$.
On probabilities on $K_M^0$, the map $\mathcal T_{D,\nu}$ is an
affine homeomorphism onto its image for weak convergence of measures.
The image is a compact simplex with extreme points exactly the laws
$Q^u_{D,\nu}$ for $u\in K_M^0$.

Thus for incompressible flows the path law from one fixed point
determines continuously the joint law of any finite number of paths
in the same flow, with arbitrary fixed starting points, positive
diffusivities and conditionally independent noises.
\end{theorem}

The idea is to give extra weight to paths that travel round the
torus in a short time. Subtract that trip from the path. Its duration
controls the change in the remaining path law, but its length controls
the signal. In the limit the signal records circulation. We average
over the location of the trip before taking moments, so we need no
trace of a rough velocity on a specified curve.

\subsection{Adding and subtracting a trip}
Choose jointly Borel representatives by taking limits of smooth
approximate identities after zero extension in time. Use zero where
the limit fails. Each approximation is continuous in the field and
the evaluation point by weak star convergence and continuity of
translations in $L^1$. Positive normalized kernels preserve the bound.

We give the bounded case of Girsanov's formula used here. For bounded
progressively measurable $b$, put
\[
 R_t=\exp\left(\int_0^t b_s\cdot dW_s-\tfrac12\int_0^t|b_s|^2ds\right),
 \qquad X_t=W_t-\int_0^t b_s\,ds .
\]
It\^o's formula gives $dR=Rb\cdot dW$. Stopping when $R$ reaches
an integer level and applying the same formula to $R^2$ gives
$\E R_{t\wedge\tau}^2\le e^{t\|b\|_\infty^2}$ by Gronwall.
Thus $R$ is a martingale by uniform integrability. For every real
vector $p$, the product $R_t\exp(\mathrm i p\cdot X_t+|p|^2t/2)$
is also a martingale: the drift cancels and the same stopped bound
applies up to a fixed factor. Under density $R_T$ the conditional
characteristic functions therefore give independent Gaussian increments
of $X$ with Brownian covariance. The initial law stays unchanged.

For each field, this change of measure gives existence and
uniqueness in law. Indeed the stochastic exponential for adding
$u/\sqrt{2D}$ to the Brownian driver is a martingale by boundedness.
Removing the drift on any solution gives the reverse change. Substitution
of the shifted driver into the exponential gives the reciprocal density,
now determined by the free path. Indeed its lifted displacements give
the free driver and the stochastic integral is an $L^2$ limit of
adapted step integrals on that path space. Thus the path law is equivalent to the
driftless law. Positive-time Brownian densities and Fubini imply
zero occupation time for space-time null sets, so the representative
does not matter. We prove continuity of the law kernel below without
using identification.

For a deterministic step velocity $v$, set $\ell_t=\int_0^t v_s\,ds$.
Suppose each trip ends at its starting point modulo the lattice:
$v$ vanishes outside disjoint intervals of total duration $\eta$,
and its integral on each interval belongs to $\Z^d$. Put $L=\int_0^T|v_t|dt$.
The path gives the weight
\[
 H_v(Y)=\exp\left\{\frac1{2D}\int_0^T v_t\cdot dY_t
                  -\frac1{4D}\int_0^T |v_t|^2dt\right\}.
\]
The first integral uses increments of any continuous lift. Define
\[
 A_v(u,Y)=\frac1{2D}\int_0^T v_t\cdot u(t,Y_t+\ell_t)\,dt.
\]
For every measurable $|F|\le1$ we claim
\begin{equation}\label{loopshift}
 \left|\E[H_v(Y)F(Y-\ell)]-\E[e^{A_v(u,Y)}F(Y)]\right|
 \le e^{ML/(2D)}\sqrt{e^{2M^2\eta/D}-1}.
\end{equation}
Condition on $u$. Replacing $dY_t$ by $dY_t-u(t,Y_t)dt$ in
$H_v$ gives the density adding drift $v$. Under this new law
$X=Y-\ell$ has drift $u(t,x+\ell_t)$. The factor left over from
$H_v$ is exactly $e^{A_v(u,X)}$. To pass from the original law to
the law of $X$, the Brownian drift change $b$ has squared integral
at most $2M^2\eta/D$, since it vanishes off the trips. Its density
$R$ satisfies $\E R^2\le e^{2M^2\eta/D}$: the square equals the
stochastic exponential for $2b$ times $\exp(\int|b|^2)$.
Apply Cauchy--Schwarz to $R-1$ and use $|A_v|\le ML/(2D)$.
This proves \eqref{loopshift} after averaging over $u$.

\subsection{Moments of spatial averages}
For $k\in\Z^d$ define
\[
 Z_k(t,x)=\exp\left\{\frac1{2D}\int_0^1 k\cdot u(t,x+rk)\,dr\right\}.
\]
This defines a space-time equivalence class by translation invariance
and Fubini. We show that the observed law gives
\begin{equation}\label{probes}
 \E\left[F(Y)\prod_{j=1}^m\int_0^T\!\int_{\T^d}
 g_j(t,x)Z_{k_j}(t,x)\,dx\,dt\right]
\end{equation}
for every finite list of integer vectors and real Borel tests
$|g_j|\le1$. Repetitions are allowed.

For $a\in[0,1)^d$ take the polygon $\gamma$ through
$0,a,a+k,k$ on three equal time intervals in $[0,1]$.
Run it in $[t,t+h]$ with velocity $\gamma'(r)/h$ at $t+hr$.
Its contribution to $2DA_v$ is
\[
 \int_0^1\gamma'(r)\cdot u(t+hr,Y_{t+hr}+\gamma(r))\,dr.
\]
In $L^1$ over the joint law and $dt\,da$ on $0\le t\le T-h$,
we can replace $t+hr$ by $t$ in both places with error tending to zero.
Indeed for fixed $u,Y,a,r$ this is translation by $hr$ of the
bounded measurable function $s\mapsto u(s,Y_s+\gamma(r))$ extended by zero.
Translation is continuous in $L^1(ds)$. Dominated convergence applies
since $|\gamma'|\le3(\sqrt d+|k|)$. This convergence uses each fixed
mixing law, not a uniform translation estimate over $K_M$.
Now the outward and return segments
cancel by periodicity. The remaining integral is $2D\log Z_k(t,Y_t+a)$.

Take one trip per factor. Integrate \eqref{loopshift} over all
$(t_j,a_j)$ with the intervals disjoint and contained in $[0,T]$.
In place of $F$ use the path function
\[
 X\longmapsto F(X)\prod_j g_j(t_j,X_{t_j}+a_j).
\]
The left expectation with $H_v$ is observable, including the subtraction
of $\ell$ in this function. All parameter integrals are measurable
by the finite increment formula and Fubini. Their absolute integrability
follows from the tilt above, which gives $\E H_v\le e^{ML/(2D)}$.
Here $L\le\sum_j(2\sqrt d+|k_j|)$ and $\eta=mh$.
The comparison error vanishes. The exponential on the right has
bounded argument, so the preceding $L^1$ limit applies to the sum
of the trip contributions. The excluded parameter volume tends to
zero, and the limiting integrand is bounded. Changing variables
$x_j=Y_{t_j}+a_j$ modulo one now gives \eqref{probes}.

Choose a countable complete bounded real trigonometric basis in
space-time, rescaling each test to have supremum at most one.
Every finite list of tested coordinates has compact range up to
closure since $|\log Z_k|\le M|k|/(2D)$. Polynomial approximation on
the containing box and arbitrary path indicators $F$ give its joint
law with $Y$. Hilbert coordinates generate the Borel sets, so this
determines all the $Z_k$ jointly in $L^2$ together with $Y$.
On the indicated range the logarithm is Lipschitz for each fixed $k$.
Thus we also know the joint law of $2D\log Z_k$.

\subsection{Which velocities do the trips see?}
Use spatial Fourier coefficients with phase $e^{-2\pi i p\cdot x}$.
Translation by $rk$ and integration in $r$ give
\[
 2D\widehat{\log Z_k}(t,p)=\mathbf1_{\{p\cdot k=0\}}\,k\cdot\widehat u(t,p)
 \quad\text{in }L^2(0,T).
\]
For $p\ne0$ choose $i$ with $p_i\ne0$. The vectors
$p_i e_j-p_j e_i$ for $j\ne i$ span $p^\perp$.
For $p=0$ the coordinate windings give the entire time-dependent mean.
Fourier reconstruction therefore yields the joint law of $(\mathsf Pu,Y)$.
On $K_M$ the weak star and $L^2$ Borel sets agree: Hilbert coordinates
are weak star continuous and the countable coordinates generate the
$L^2$ Borel sets. Conversely, approximate $L^1$ tests by $L^2$ tests
and use metrizability and separability of the compact ball.

\subsection{Continuity}
Let $H_a$ be the heat semigroup at diffusivity $D$ and $P^u_{s,t}$
the transition operators of \eqref{tracer}. The change of measure
factors at deterministic times by independent Brownian increments.
For clarity, one can first use smooth drifts and then mollify a
bounded drift. The approximants converge almost everywhere and hence
in mean square along Brownian paths from every fixed start by positive-time
densities. The stochastic integrals converge by the It\^o isometry.
The densities converge in $L^1$ by the uniform second moment bound
above. This gives Borel transition kernels as pointwise limits.
The Markov identity passes to the limit for bounded Borel tests by
total variation convergence on paths and bounded convergence for the
later transition kernel.

Apply It\^o's formula to $H_{t-r}f(Y_r)$ up to $t-\epsilon$.
For continuous $f$, uniform heat approximation and
$\|\nabla H_a\|_{\infty\to\infty}\le C_D a^{-1/2}$ give
\[
 P^u_{s,t}f=H_{t-s}f+
 \int_s^t P^u_{s,r}(u(r,\cdot)\cdot\nabla H_{t-r}f)\,dr.
\]
The derivative bound follows by integrating the absolute gradient
of the Euclidean Gaussian before periodization. The formula extends
to bounded Borel tests by bounded pointwise convergence and the
monotone class theorem, since the differentiated kernel is integrable.

Iterate on the leftmost transition operator. The term with $n$
drift factors and the remainder at that order are each bounded by
\[
 \|f\|_\infty(M C_D)^n
 \frac{\Gamma(1/2)^n(t-s)^{n/2}}{\Gamma(1+n/2)}.
\]
Indeed, both initial operators $H_{r_1-s}$ and $P^u_{s,r_1}$ are
contractions. Repeated beta integration of
$\prod_{i=1}^n(r_{i+1}-r_i)^{-1/2}$ on
$s<r_1<\cdots<r_n<r_{n+1}=t$ gives the displayed ratio with its time power.
These bounds are summable. Each heat term integrates components of
$u^{\otimes n}$ against an $L^1$ kernel, even from a point, since the
first heat kernel has mass one and the same derivative bounds apply
in absolute value. Finite sums of product kernels approximate it in
$L^1$, with integration error at most $M^n$ times the approximation error.
Thus every term is weak star continuous. The same proof works for
products of continuous observation tests by inserting this series in
each successive time gap. This proves finite-dimensional convergence.
The Brownian modulus of continuity plus $M$ times the time increment
gives uniform tightness.

Consequently $u\mapsto Q^u_{D,\nu}$ is weakly continuous, as is
integration of this kernel against the mixing law. On $K_M^0$ we
have injectivity. Compactness of the space of mixing laws gives the
continuous inverse. Affineness transports the probability simplex
and its point masses. Finite products of conditional path laws are
continuous in the field, so integrating them against the recovered
law proves the last assertion of Theorem~\ref{oneflow}.

\subsection{Limits of identification}
Positive diffusivity gives the change of path measure and a positive
transition density for the reference motion. Boundedness controls the
likelihood ratios and puts the exponential moments problem on a compact
interval. Incompressibility rules out the gradient component that
closed trips cannot see.

Without incompressibility, start at zero and put
\[
 h_\pm(t,x)=1\pm c e^{-4\pi^2D(T-t)}\sin(2\pi x_1),\qquad 0<c<1.
\]
Both solve the backward heat equation and equal one at $(0,0)$.
By It\^o's formula their terminal values tilt Brownian motion to
the bounded gradient drifts $2D\nabla\log h_\pm$. Their equal mixture
is Brownian motion, since the two densities average to one.
At $D=0$ in dimension at least two, the shear
$e_1\sin(2\pi x_2)$ and zero both keep a particle at the origin.
The uniform velocity bound controls both the change of measure and
the compact moment problem. Without any integrability restriction even
the spatially constant velocity $e_1/t$ lacks a finite drift integral
from zero. We make no claim that boundedness is necessary for uniqueness.

\section{One path or two pairs of endpoints?}\label{trials}

Fix $D,T,M>0$, $d\ge2$ and a smooth nonconstant real dye $f$.
Subtract its mean and choose axes so $\partial_1 f\not\equiv0$.
In a field $u\in K_M^0$ the dye evolves by
\[
 \partial_t\theta+u\cdot\nabla\theta=D\Delta\theta,\qquad \theta(0)=f.
\]
We estimate the mean energy lost to diffusion,
\[
 j(\mu)=\int J_D(u)\,\mu(du),\qquad
 J_D(u)=D\int_0^T\|\nabla\theta(t)\|_2^2\,dt.
\]
Each of $n$ independent experiments draws a new field with law $\mu$.
Within an experiment all particles share the field, with independent
uniform starts and independent Brownian motions. Risk means the infimum
over estimators of the supremum over probabilities on $K_M^0$ of expected
absolute error. Write $R_1(n)$ for one continuous track per experiment
and $R_2(n)$ for the starts and finishes of two particles.

\begin{theorem}\label{pairs}
For all sufficiently large $n$,
\[
 R_1(n)\ge c/\log n,\qquad R_1(n)\to0,\qquad
 c n^{-4/(8+d)}\le R_2(n)\le C n^{-4/(8+d)}.
\]
Any fixed number $b\ge2$ of particles gives the same endpoint rate.
With one particle the endpoint risk stays bounded away from zero.
All lower bounds hold for mixtures of smooth shears. The positive
constants depend only on $D,T,M,d,f$ and, where applicable, $b$.
\end{theorem}

The lower bounds use two different losses of information. Endpoints
hide the time of a randomly shifted pulse. A continuous track records
the time but rarely crosses between distant strips during a short pulse.

\subsection{Two descriptions of the remaining dye}
Let $S_t$ denote heat evolution at diffusivity $D$. Given $u$, start
$Z^1,Z^2$ at the same uniform point with independent noises and drift
$-u(T-t,x)$. Write $\E_u$ for expectation given the field. Then
\begin{align}
 \int\theta(T,y)\phi(y)\,dy&=\E_u[f(Y_0)\phi(Y_T)],\label{signed}\\
 J_D(u)&=\tfrac12(\|f\|_2^2-\|\theta(T)\|_2^2)
 =\tfrac14\E_u|f(Z_T^1)-f(Z_T^2)|^2.\label{dyeid}
\end{align}
The second formula is a scalar fluctuation--dissipation identity
\cite{de}. Here is a justification for our rough fields.

First suppose that the velocity is smooth.
Project the equation and initial data onto frequencies $|p|\le N$,
giving a linear ordinary differential system. Differentiate in space
up to order $k$ and test against the corresponding derivatives. The
projection drops out of each pairing. Transport of the highest derivative
integrates to zero. All remaining products have a bounded derivative
of $u$ and at most $k$ derivatives on the scalar. Hence
$\partial_t\|\theta_N\|_{H^k}^2\le C_k\|\theta_N\|_{H^k}^2$ with the
sum-of-derivatives norm. Gronwall gives uniform bounds for every $k$.
The equation gives the same bounds for each time derivative by induction,
using two more spatial orders per step. Cauchy--Schwarz on Fourier
coefficients thus gives uniformly small high-frequency tails in every
fixed derivative. The finitely many low modes are equicontinuous.
Diagonal extraction gives smooth convergence along a subsequence and
the limit solves the equation by passage in each Fourier mode.

Condition on the additive noise. Subtracting
the noise leaves an ordinary differential equation with translated
divergence-free velocity. Its flow preserves volume by the Jacobian
equation. Running the inverse map from $y$ uses velocity $-u(T-t,x)$
and the reversed increments $W_{T-t}-W_T$, which form a Brownian motion
in law. Thus a change of variables gives \eqref{signed} with density
$\E_u[f(Z_T^1)\mid Z_0^1=y]$. This density equals $\theta(T,y)$
by It\^o's formula for $\theta(T-t,Z_t^1)$. Both final positions
are uniform. Conditional independence given their common start gives
the last equality in \eqref{dyeid}. Testing the equation against
$\theta$ gives the energy equality.

Convolve the velocity to obtain smooth divergence-free $u_i$ with
the same bound converging in space-time $L^2$. The representation
at every time bounds $|\theta_i|$ by $\|f\|_\infty$. For
$v=\theta_i-\theta_j$, integration by parts puts the derivative in
the forcing term on $v$. Young's inequality gives
\[
 \|v(t)\|_2^2+D\int_0^t\|\nabla v\|_2^2\,ds
 \le D^{-1}\|f\|_\infty^2\int_0^t\|u_i-u_j\|_2^2\,ds.
\]
This gives a limit in $C_tL^2_x\cap L^2_tH^1_x$ solving the equation
in distributions since $u_i\theta_i\to u\theta$ in $L^2$.
For uniqueness, the difference at equal drift has time derivative in
$L^2_tH^{-1}_x$. Spatial Fourier truncation gives the energy identity
by passing to the limit in the dual pairing. The transport term vanishes
by $H^1$ approximation in space and boundedness of $u$. The path laws
in both directions converge at every starting point by Section~\ref{flow}.
Integrating over starts proves both formulas, first for continuous
$\phi$ and then for bounded Borel $\phi$ by equality of measures.
Uniform marginals also pass to the limit.

In particular $J_D$ is continuous for the weak star topology by
\eqref{dyeid}, since reversal is weak star continuous. In fact every
continuous real $G$ on $K_M^0$ admits uniformly consistent estimation
of $\int G\,d\mu$ from one track per draw. The functions
$u\mapsto\E_u F(Y)$ for bounded continuous $F$ form a dense linear
subspace of $C(K_M^0)$. Otherwise Hahn--Banach and the representation
of continuous linear functionals give a nonzero signed measure
annihilating them. Its positive and negative parts have equal mass
by $F=1$. Normalizing gives distinct probabilities with identical path
laws, contrary to Theorem~\ref{oneflow}. Approximate $G$ within
$\epsilon$ and average the corresponding $F$ to get risk at most
$\epsilon+\|F\|_\infty/\sqrt n$. This proves the consistency assertion.

\subsection{Estimating a squared norm}
For integer $K\ge1$, set
\[
 H_K(z)=\sum_{|p|\le K}e^{2\pi i p\cdot z},\qquad
 B_K=f(Y_0^1)f(Y_0^2)H_K(Y_T^1-Y_T^2),
\]
where $p\in\Z^d$. The statistic is real. By \eqref{signed} and
conditional independence its conditional mean is
$\sum_{|p|\le K}|\widehat\theta(T,p)|^2$. Its conditional second moment
is at most $\|f\|_\infty^4\|H_K\|_2^2\le CK^d$ by uniformity at time $T$.

For smooth fields, testing against $-\Delta\theta$ and absorbing the
Laplacian by Young's inequality gives
$\frac{d}{dt}\|\nabla\theta\|_2^2\le(M^2/D)\|\nabla\theta\|_2^2$.
Hence the gradient norm stays uniformly bounded. For projection onto
frequencies above $K$, variation of constants with $\lambda=4\pi^2 DK^2$
gives
\[
 \|\Pi_{>K}\theta(T)\|_2\le e^{-\lambda T}\|f\|_2+
 M\int_0^T e^{-\lambda(T-t)}\|\nabla\theta(t)\|_2\,dt\le CK^{-2}.
\]
The last bound passes to the limit in $L^2$. Thus the missing squared
mass is $O(K^{-4})$. Averaging $(\|f\|_2^2-B_K)/2$ gives risk at most
$C(K^{-4}+K^{d/2}/\sqrt n)$. Choose $K\asymp n^{1/(8+d)}$.

\subsection{A pulse whose time one pair of endpoints cannot reveal}
Fix smooth nonzero $0\le w\le1$ supported inside $(0,1)$. For large
$K$ and small fixed $0<\eta<1$, let $\mathcal Q$ contain the integer
vectors satisfying
\[
 1\le q_1\le\eta K,\quad K<q_2\le2K,\quad
 1\le q_i\le K\ (i>2),\qquad \gcd(q_1,q_2)=1.
\]
No two are parallel. We have $|\mathcal Q|\ge cK^d$ since at most
$\sum_{r=2}^K(\eta K/r)(K/r+1)\le 3\eta K^2/4+O(K\log K)$
pairs fail coprimality, using $\sum_{r\ge2}r^{-2}\le1/4+\int_2^\infty t^{-2}dt$.
Choose $q$ uniformly and independently choose $\phi$ uniformly on
$[0,2\pi)$. Set $a=(q_2,-q_1,0,\ldots,0)/\sqrt{q_1^2+q_2^2}$
and $h=K^{-2}$. Compare the two smooth shears
\begin{equation}\label{pulse}
 u_l(t,x)=Ma\,w((T-t)/h-l)\cos(2\pi q\cdot x+\phi),\qquad l=0,1.
\end{equation}
At fixed $q,\phi$ write $p_l(x,y)$ for the density of the two endpoints
of one particle. Averaging the transition during the pulse over phase
gives a translation-invariant operator, since translation shifts the
uniform phase. It commutes with heat evolution, an average of translations.
The total heat time outside the pulse is $T-h$ in both cases. Hence
$\E_\phi p_0=\E_\phi p_1=:\bar p$ for every $q$.

Write $G_t$ for the heat kernel. Running the inverse map as above gives,
with $s_l=(l+1)h$,
\begin{align*}
 p_l(x,y)&=\E G_{T-s_l}(y+\sqrt{2D}W_{s_l}-a L_l-x),\\
 L_l&=M\int_{lh}^{s_l}w(s/h-l)
 \cos(2\pi q\cdot(y+\sqrt{2D}W_s)+\phi)\,ds .
\end{align*}
Indeed $q\cdot a=0$, so advection does not affect the phase.
Since $|L_l|\le Mh$ and $T-s_l\ge T/2$, positivity and the bounded
gradient of the heat kernel give
\begin{equation}\label{pulsebounds}
 p_l\ge c_T>0,\qquad \|p_l-G_T(y-x)\|_\infty\le Ch.
\end{equation}

\paragraph{Separation of the targets.}
Integrate against $f(x)$ and expand $S_{T-s_l}f$ to first order in
$-aL_l$. The constant term averages to $S_T f(y)$. Replacing the
gradient by $\nabla S_T f(y)$ costs $O(h^{3/2})$ since its derivatives
are bounded and $\E|W_{s_l}|=O(\sqrt h)$. The Taylor remainder is
$O(h^2)$. Taking the Gaussian mean in $L_l$ gives uniformly
\begin{align*}
 \theta_l(T,y)&=S_T f(y)-Mh b_l(a\cdot\nabla S_T f(y))
 \cos(2\pi q\cdot y+\phi)+O(h^{3/2}),\\
 b_l&=e^{-l\alpha}\int_0^1 w(r)e^{-\alpha r}\,dr,
 \qquad \alpha=4\pi^2 D|q|^2h.
\end{align*}
The phase means agree. Thus subtracting $S_T f$ before
squaring preserves the contrast. The difference
of phase-averaged squared norms, first minus second, is
\[
 \tfrac12 M^2h^2(b_0^2-b_1^2)\|a\cdot\nabla S_T f\|_2^2+O(h^{5/2}).
\]
Here $\alpha$ stays in a compact subinterval of $(0,\infty)$, so
$b_0^2-b_1^2$ stays positive uniformly. Heat multipliers never vanish,
so $\|\partial_1 S_T f\|_2>0$. Choose $\eta$ small enough that
$|a-e_1|\|\nabla S_T f\|_2\le\|\partial_1 S_T f\|_2/2$.
By \eqref{dyeid} the targets differ by at least $ch^2$ after averaging
over $q$. Fixing one large $K$ proves impossibility for one endpoint pair.

\paragraph{Distance between endpoint laws.}
For fixed $b\ge2$ let $P_l=\E_{q,\phi}p_l^{\otimes b}$ denote the joint
density. Expand in $\bar p$ and $r_l=p_l-\bar p$. In the difference,
terms with no $r_l$ cancel and those with one vanish after phase averaging.
For each remaining subset of factors, the phase-averaged contribution
at fixed $q$ has $L^2$ norm at most $C_bh^2$ by \eqref{pulsebounds}.
Translate both endpoints of one selected $r_l$ factor by $z$.
As a function of $z$ it has frequencies only at nonzero multiples of
$q$, since translation adds $2\pi q\cdot z$ to its phase and the
constant term was removed. The other factors do not move. Averaging
over phase preserves this frequency restriction. Thus different $q$
give orthogonal terms, by integrating their inner product over translations.
Summing over the finitely many subsets yields
\[
 \|P_0-P_1\|_2\le C_bh^2|\mathcal Q|^{-1/2},\qquad
 \chi^2(P_0,P_1):=\int (P_0-P_1)^2/P_1\le C_b K^{-8-d}.
\]
For $n$ independent draws, $1+\chi^2$ raises to the $n$th power by
factorization. Total variation is at most half the square root of
chi-square by Cauchy--Schwarz. Taking $K=\lceil A n^{1/(8+d)}\rceil$
for large fixed $A$ keeps total variation below $1/2$. Integrating
the sum of absolute errors on the common part of two laws gives at
least their target separation times one minus total variation. Hence
the larger risk is at least a quarter of the separation.

\subsection{What a continuous path misses}
For any fixed finite number of strips we can choose smooth nonnegative
profiles $A_i(x_2)$ with separated supports and sum at most $M$ so that
on a closed interval $L\subset(0,T)$ of positive length,
\begin{equation}\label{positiveheat}
 \langle B_s(A_i),B_s(A_j)\rangle>c_*>0\quad(i\ne j),\qquad
 B_s(A)=S_s(A\,\partial_1 S_{T-s}f).
\end{equation}
At $s=T/2$ choose a slice $x_2=z$ where the derivative is not
identically zero. For unit-mass bumps concentrating near $z$, heat
kernel continuity gives convergence in $L^2$ to the heat convolution
of the slice measure weighted by this derivative. It is nonzero since
heat multipliers never vanish and Fourier coefficients determine finite
measures. Choose disjoint bumps close enough to this common limit
after convolution. Scale them down and use continuity in $s$.

Use two such profiles $A,B$. Divide backward time into intervals
$I_i=[ih,(i+1)h]$, $h=T/m$, keeping those contained in $L$.
Write $w_i(s)=w((s-ih)/h)$. For independent fair signs $\xi_i$ compare
the ensembles $\tau=\pm1$ given by
\[
 u(T-s,x)=e_1\sum_i\xi_i w_i(s)(A(x_2)+\tau B(x_2)).
\]
Condition on the vertical path of a forward tracer. It is free Brownian
motion on the circle from a uniform start. Unless a time interval
visits both supports, changing the signs on intervals visiting $B$
couples the complete tracks exactly. This preserves the conditional
sign law. Crossing a gap of width $r>0$ requires a lifted displacement
from the interval start of at least $r/2$ at some time. Applying the
exponential Brownian martingale stopped at that level in either direction
gives probability at most $2e^{-r^2/(16Dh)}$. Thus the total variation
of the single-track laws is at most $2m e^{-c_0/h}$.

To compute the contrast, take free Brownian paths $Z^1,Z^2$ at
diffusivity $D$ from the same uniform point with independent noises.
Set $a_i^r=\int_{I_i} w_i(s)A(Z^r_{s,2})\,ds$ and define $b_i^r$
using $B$. The reversed endpoints are $Z_T^r-e_1 X_r$ where
$X_r=\sum_i\xi_i(a_i^r+\tau b_i^r)$. By \eqref{dyeid},
\[
 j_\tau=\tfrac12\left(\|f\|_2^2-
 \E f(Z_T^1-e_1 X_1)f(Z_T^2-e_1 X_2)\right).
\]
Expand the product through degree three. Odd degrees vanish by sign
symmetry. Only paired indices survive in a fourth moment, so
$\E_\xi X_r^4\le3(mM^2h^2)^2=O(h^2)$, bounding the expected remainder.
In degree two only equal indices survive. Same-path differences contain
$a_i^r b_i^r$, bounded by $M^2h^2$ and zero except on a crossing.
Thus with $F_r=\partial_1 f(Z_T^r)$ the mixed term gives
\[
 j_+-j_-=-\sum_i\E F_1F_2(a_i^1 b_i^2+b_i^1 a_i^2)+O(h^2).
\]
Write $\beta=\int_0^1w$. The Markov property gives
\[
 \E[F_r a_i^r\mid Z_0^r=x]=\int_{I_i} w_i(s) B_s(A)(x)\,ds
 =h\beta B_{ih}(A)(x)+o(h).
\]
Continuity gives uniformity in $i,x$. The same holds for $B$. Conditional independence
and \eqref{positiveheat} give at least $ch^2$ per summand before the
minus sign. There are order $1/h$ summands. Hence $|j_+-j_-|\ge ch$.
Take $m=\lceil C_0\log n\rceil$ with $c_0 C_0/T>2$. Coupling all
experiments gives total variation at most $2nm e^{-c_0/h}=o(1)$.
The common-part argument proves the remaining lower bound in
Theorem~\ref{pairs}.

\section{The exact number of tracers for a polynomial rate}\label{which}

Keep the experiment of Section~\ref{trials}. The attainable values
$I=J_D(K_M^0)$ form a compact interval by continuity and convexity
of the field class. The pulse contrast shows that it has positive length.
For $g\in C(I)$ the new target is $\int g(J_D(u))\,\mu(du)$.
A polynomial rate means worst-case expected absolute error $O(n^{-a})$
for some $a>0$.

\begin{theorem}\label{hierarchy}
For each fixed integer $b\ge1$ the following are equivalent:
\begin{enumerate}
\item The target admits a polynomial rate from $b$ continuous tracks per draw.
\item It admits a polynomial rate from their endpoints alone.
\item On $I$, $g$ is a polynomial of degree at most $\lfloor b/2\rfloor$,
including the zero polynomial.
\end{enumerate}
Otherwise even the continuous-track risk is at least
$c(\log n)^{-2(b+1)}$ for all sufficiently large $n$, already for
mixtures of smooth fields. The constant can depend on $b,g$ and the
fixed parameters of Section~\ref{trials}. One continuous track per draw
still gives uniform consistency for every such continuous target.
\end{theorem}

Thus the $q$th moment needs exactly $2q$ particles for polynomial
accuracy. No fixed number suffices for a nontrivial Laplace transform.
The upper bound explains the number two: each squared norm uses a
pair. For the converse we first rule out degree above $b$ by stirring
at the last instant. Moving the stirring earlier allows diffusion to
couple pairs of regions. This halves the degree bound.

\subsection{Products and parity}
For a monomial of degree $1\le q\le b/2$, multiply the estimates
$(\|f\|_2^2-B_K)/2$ from $q$ disjoint pairs in each experiment.
By conditional independence the conditional mean is $J_D(u)^q+O(K^{-4})$
and the second moment is $O(K^{dq})$, uniformly in the field.
Average over draws and take $K\asymp n^{1/(8+dq)}$. Linear combinations
give the polynomial claim since constants need no observations.
Tracks include endpoints. The consistency argument in Section~\ref{trials}
applies to $G=g\circ J_D$.

For the lower bounds, insert $m>b$ pulses in separated closed regions
during one interval of length $h$. Give pulse $i$ a sign $\xi_i$.
Allow a common smooth base velocity, keeping total speed at most $M$.
Compare uniform sign vectors conditioned on product $+1$ or $-1$.
Their marginals on every proper subset agree. The total variation
between the two laws of $b$ complete tracks is at most
\begin{equation}\label{manyrare}
 C e^{-c/h}.
\end{equation}
Indeed under the common free Brownian law the likelihood factors into
a base term and one factor per sign. The cross products of distinct
pulses vanish in the squared drift. If no particle visits a region,
its factor is one, as follows by stopping the stochastic integrals
at first entry. Thus the averaged likelihoods agree unless the tracks
visit every region. Then one particle visits two regions. Its drift
contributes at most $Mh$ to the displacement. The Brownian maximum
bound of Section~\ref{trials} gives \eqref{manyrare} under either law
for small $h$, uniformly for fixed separation and $b$.

For a function of the signs put
\[
 [F]_* = 2^{-m}\sum_{\xi\in\{-1,1\}^m} F(\xi)\prod_i\xi_i .
\]
The two conditional means differ by $2[F]_*$. If $|[F]_*|\ge c'h^l$
for all small $h$, choose $h=c''/\log n$ with $0<c''<c$.
The distance for $n$ draws tends to zero by \eqref{manyrare}.
The common-part argument gives risk at least a constant times
$(\log n)^{-l}$. The fields can depend on $h$.

\subsection{Terminal stirring}
We need a way to vary dissipation independently in many small regions.
For a smooth base field write $\vartheta=\theta(T)$ and set
\[
 W_{ij}=\partial_i\vartheta\,\partial_j\Delta\vartheta
        -\partial_j\vartheta\,\partial_i\Delta\vartheta .
\]
Where one component is nonzero, any sufficiently small ball admits a
smooth divergence-free velocity $v$ supported there with
$\int\Delta\vartheta\,v\cdot\nabla\vartheta\ne0$. Indeed take
$v=e_i\partial_j\psi-e_j\partial_i\psi$ for a nonnegative bump there.
Integration by parts gives $-\int\psi W_{ij}$.

We first compute the effect of such velocities. For a smooth family
$u_y$ of smooth fields and fixed separated smooth velocities $v_i$,
add on $[T-h,T]$ the pulse
$w((t-T+h)/h)\sum_i\xi_i v_i$. Denote the resulting dissipation by
$F_h(y,\xi)$. For every integer $N\ge2$,
\begin{align}
 F_h(y,\xi)&=J_D(u_y)+d_0(y,h)+\sum_i\xi_i d_i(y,h)+O(h^{N+1}),
 \label{localpulse}\\
 d_0&=O(h^2),\qquad d_i=h^2 c_i(y)+O(h^3)\quad(i\ge1),\notag\\
 c_i(y)&=2D\left(\int_0^1(1-r)w(r)\,dr\right)
 \int\Delta\vartheta_y\,v_i\cdot\nabla\vartheta_y .\notag
\end{align}
The estimates hold in any fixed $C^k$ norm in $y$ on compact parameter
intervals. The first change for a single real amplitude $z$ is
$zh^2 c_1+O(h^3)$, also after differentiation in $z$ on bounded sets.

Here are details of the expansion. Smooth spatial and parameter
derivatives of the scalar are uniformly bounded to any fixed order.
Indeed in the reversed representation from Section~\ref{trials},
subtract the Brownian path and differentiate the ordinary integral
equation. At each order the highest derivative enters linearly with
coefficient bounded by the spatial gradient of the velocity. The other
terms involve bounded derivatives of the velocity and lower derivatives
of the flow. Induction and Gronwall give bounds independent of the
noise and $h$, since no pulse time derivative occurs. The same bounds
allow differentiation under expectation. The equation gives all time
derivatives needed for the unperturbed family.

In time $s=(t-T+h)/h$ the evolution operator in the equation is
\[
 h\left(D\Delta-u_y(T-h+hs)\cdot\nabla-w(s)\sum_i\xi_i v_i\cdot\nabla\right).
\]
Iterate its integral equation through order $N$. The remaining integral
contains $N+1$ factors of $h$ and uses at most $2(N+1)$ additional
spatial derivatives. Taylor expand the base coefficients and the initial
scalar at $T-h$ about $T$. Each coefficient uses only derivatives at
the same spatial point. Even after squaring the gradient, products
involving two distinct profiles vanish by separation. Powers of each
sign reduce to one or the sign. Relative to the unperturbed solution,
the scalar changes in $C^1_x$ by
\[
 -h\left(\int_0^s w(r)\,dr\right)\sum_i\xi_i v_i\cdot\nabla\vartheta_y+O(h^2).
\]
Integrate the gradient cross term over $h\,ds$ and integrate by parts
in space to obtain \eqref{localpulse}.

\begin{lemma}\label{regularflow}
For every interior $y_0\in I$ there is a smooth family $u_y$ near
$y_0$ of smooth solenoidal fields with speed strictly below $M$,
$J_D(u_y)=y$ and $W$ nonzero somewhere at $y_0$.
\end{lemma}
\begin{proof}
First, the terminal scalar of any smooth field is nonconstant.
Its mean remains zero. While $E=\|\theta\|_2^2>0$, set
$R=\|\nabla\theta\|_2^2/E$ and $V=-\Delta\theta-R\theta$.
Since $V$ is orthogonal to $\theta$,
\[
 E'=-2DRE,\qquad R'=2\langle V,-DV-u\cdot\nabla\theta\rangle/E
 \le M^2 R/(2D).
\]
Thus $R$ stays bounded and $E$ cannot reach zero.

Join smooth fields with dissipation on opposite sides of $y_0$ by a
straight segment $u_s$, $0\le s\le1$. Convolution and slight contraction
give such endpoints with strict speed margin. We perturb the whole
segment to avoid fields with $W$ identically zero.

At each fixed $s$, choose two distinct points with nonzero terminal
gradient. At each point take centered orthonormal local coordinates
with first axis along this gradient. The two evaluations of $W_{12}$
in the respective frames have independent velocity derivatives.
Indeed a smooth pulse of unit time integral with spatial profile $v$
immediately before $T$ gives terminal first variation tending to
$-v\cdot\nabla\vartheta$ in $C^3$ as its duration shrinks. This follows
by differentiating the first-order scalar expansion above at amplitude
zero and dividing by $h\int_0^1 w$, using three spatial derivatives.
Use disjoint neighborhoods and take $v=(\partial_2\psi,-\partial_1\psi,0,\ldots)$
with $\psi=x_2^4/24$ near the point, smoothly cut off inside its chart.
The limiting variation has zero gradient there and its
$\partial_2\Delta$ derivative equals $-\partial_1\vartheta$.
Thus the limiting derivative matrix is diagonal with nonzero entries
$-(\partial_1\vartheta)^2$. Short fixed pulses give rank two.

By compactness select finitely many such pairs of directions, denoting
all directions by $v_1',\ldots,v_p'$. In the family
$u_s+\sum_\alpha z_\alpha v_\alpha'$ one selected evaluation pair
still has rank two in $z$ at each $(s,z)$ for all sufficiently small
$|z|$, by openness and compactness. Extend $s$ slightly at the ends.
On each rank-two open set the common zeros of that pair form a smooth
manifold of dimension $p-1$. Its projection to $\R^p$ has measure zero:
cover by countably many compact chart pieces with Lipschitz maps.
Covering a bounded parameter piece by $O(\epsilon^{1-p})$ cubes of
side $\epsilon$ gives image volume $O(\epsilon)$. Thus some arbitrarily
small common $z$ avoids identically zero $W$ along the segment while
preserving the speed margin and the endpoint inequalities.

Some member now realizes $y_0$. Choose a local velocity there with
nonzero integral as above. By \eqref{localpulse} a sufficiently short
fixed pulse gives nonzero amplitude derivative of dissipation at zero.
The inverse function theorem gives the desired family.
\end{proof}

\subsection{Testing a continuous function without differentiating it}
Set $m=b+1$. In the lemma's family choose $m$ separated balls where
one component of $W$ is nonzero at $y_0$. Choose corresponding profiles
small enough to respect the speed bound. Shrink the interval so all
$c_i$ are nonzero there. For any smooth test $\varphi$ compactly
supported inside it we claim
\begin{equation}\label{distributional}
 \lim_{h\downarrow0} h^{-2m}\int\varphi(y)[g(F_h(y,\cdot))]_*\,dy
 =\left\langle g^{(m)},\varphi\prod_i c_i\right\rangle .
\end{equation}
The derivative on the right is distributional.

Fix signs and write $a(y)=F_h(y,\xi)-y$. For smooth $g$, Taylor
expansion followed by integration by parts gives
\[
 \int\varphi(y)g(y+a(y))\,dy
 =\sum_{r=0}^m\frac{(-1)^r}{r!}\int g(y)(\varphi a^r)^{(r)}(y)\,dy
 +O(\|g\|_\infty h^{2m+2}).
\]
Indeed the integral remainder uses $g^{(m+1)}(y+t a(y))$ against
$\varphi a^{m+1}(1-t)^m/m!$ for $0\le t\le1$. Move each derivative
onto the weight by applying $B\mapsto-\partial_y(B/(1+t a'))$.
The denominator exceeds $1/2$ for small $h$. Since
$\|a\|_{C^{m+2}}=O(h^2)$, the resulting weight is $O(h^{2m+2})$
on a fixed compact set. Uniform approximation now gives the same
estimate for continuous $g$.

Use \eqref{localpulse} with $N=2m$. In $[a^r]_*$ for $r<m$ only
errors of order $O(h^{2m+1})$ remain, since fewer than $m$ factors
cannot contain every sign. For $r=m$ the leading term is
$m!h^{2m}\prod_i c_i$. These statements hold in $C^m$, proving
\eqref{distributional}.

If $g$ is not polynomial of degree at most $b$, its $m$th derivative
cannot vanish throughout the interior. Otherwise local mollification
gives polynomials of degree at most $b$ on compact subintervals.
This finite-dimensional space is closed, and overlap and continuity
give one polynomial on $I$. At a point in the support of the derivative,
the lemma supplies an interval where we can divide any test by
$\prod_i c_i$. Thus some test gives a nonzero limit. For every small
$h$ the absolute top coefficient at some $y$ in its support is at least
$ch^{2m}$, by bounding the integral by the supremum times $\|\varphi\|_1$.
Equation~\eqref{manyrare} gives the required obstruction.

\subsection{Earlier stirring and the factor of two}
It remains to exclude polynomials of degree $b/2<q\le b$ with leading
coefficient $a_q\ne0$. Use $m=2q$ strips from \eqref{positiveheat}.
For $s_0$ interior to $L$ take
\[
 u(T-s,x)=e_1 w((s-s_0)/h)\sum_{i=1}^{2q}\xi_i A_i(x_2).
\]
In the free-path formula of Section~\ref{trials} the displacements
now equal $X_r=\sum_i\xi_i a_i^r$ with
$a_i^r=\int_{s_0}^{s_0+h}w((s-s_0)/h)A_i(Z^r_{s,2})\,ds$.
Except on an event of probability $O(e^{-c/h})$, each free path visits
at most one strip. For fixed paths outside that event the product of
dye values depends on at most two signs. Expanding in the orthogonal
basis of sign products and using boundedness on the exceptional event gives
\[
 J_D(u)=d_\emptyset+\sum_i d_i\xi_i+\sum_{i<j}d_{ij}\xi_i\xi_j+O(e^{-c/h}).
\]
Taylor expansion through degree two has error $O(h^3)$ since $|X_r|\le Mh$.
Same-path products for distinct strips require a crossing. The two
cross-path products each enter with factor $-1/2$ by \eqref{dyeid}.
Conditioning on the common start as in Section~\ref{trials} gives
\[
 h^{-2}d_{ij}\longrightarrow
 -\left(\int_0^1w\right)^2\langle B_{s_0}(A_i),B_{s_0}(A_j)\rangle<0.
\]
To include all $2q$ signs requires $q$ disjoint pairs. Hence
\[
 [g(J_D(u))]_* = a_q q!\sum_{\mathcal M}
 \prod_{\{i,j\}\in\mathcal M}d_{ij}+O(e^{-c/h}),
\]
where the sum runs over perfect matchings. After division by $h^{2q}$
every matching has the same nonzero limiting sign. The parity bound
gives risk at least $c(\log n)^{-2q}$, completing Theorem~\ref{hierarchy}.

\section{Joint and separate endpoint measurements}\label{bits}

We again estimate $j(\mu)$. A detector receives exact starting and
finishing positions and can use private randomness. Before each new
draw the experimenter can choose settings using $n$, past reports and
fresh independent randomness, but no information about the current
field or particles. The settings are known to the experimenter.
A joint detector sees both particles and returns one bit. In the
separate design each of $b$ detectors sees only its own particle and
returns one of at most $L$ labels. Responses are independent given
the endpoints and settings. The detectors can share settings.

\begin{theorem}\label{binary}
With a joint binary detector the optimal worst-case expected absolute
error has order $n^{-4/(8+d)}$. For separate detectors on fixed
$b\ge2$ particles it has order
\[
 \max\{n^{-4/(8+d)},(nL)^{-4/(8+2d)}\}.
\]
The constants are uniform in integers $L\ge2$, even when $L$ varies
with $n$. They can depend on $b,D,T,M,d,f$.
\end{theorem}

Thus separate detectors need at least order $n^{d/(8+d)}$ labels
per particle to keep the full rate. A joint detector can test proximity
directly. Its one-bit output does not mean fixed internal precision.

\subsection{A joint test}
The Fej\'er kernel $F_m(t)=m^{-1}|\sum_{a=0}^{m-1}e^{2\pi iat}|^2$
has coefficients $(1-|j|/m)_+$ by counting pairs. It has integral
one and maximum $m$. Thus
\[
 V(z)=\prod_{i=1}^d(2F_{2K}(z_i)-F_K(z_i))
\]
has multipliers in $[0,1]$ equal to one on $|p|_\infty\le K$.
Its $L^1$ norm is at most $3^d$ and its supremum norm at most $(5K)^d$.
For endpoints $(x_j,y_j)$, put $A=\|f\|_\infty$,
$B=f(x_1)f(x_2)V(y_1-y_2)$ and $H=A^2(5K)^d$.
As in Section~\ref{trials}, the conditional mean of $B$ differs from
$\|\theta(T)\|_2^2$ by at most $CK^{-4}$.
With a fair sign setting $s$, return a bit $U$ of mean $(sB)_+/H$.
Given the endpoints, $2HsU$ has mean $B$ and second moment $2H|B|$.
Uniform independent final positions given the field give $\E|B|\le A^2 3^d$.
Thus the same cutoff and averaging as for $B_K$ give the full rate.
Exact endpoints can simulate any such design, giving the converse.

\subsection{Separate tests}
We estimate the squared Fourier mass on $|p|_\infty\le K$ using two
particles. The omitted mass is at most $CK^{-4}$. Suppose first
$L\ge2\cdot4^d$. Let $B$ be the largest integer in $[1,K]$ with
$2(4B)^d\le L$ and let $R=\lceil K/B\rceil$. Choose independent
uniform settings $r\in\{0,\ldots,R-1\}^d$, $\phi\in[0,2\pi)$
and $\omega\in\{0,1\}$. Each frequency in the cube belongs to one
residue class $p=r+Rm$, with $|m|_\infty\le\lceil K/R\rceil\le B$.

Particle $j$ reports a sign $s_j$ of conditional mean
\[
 A^{-1}f(x_j)\cos(2\pi r\cdot y_j+\phi+(j-1)\omega\pi/2).
\]
Independently given endpoints and settings it reports a point $z_j$
on the torus grid of denominator $4B$, with probabilities at $z$ given by
\[
 (4B)^{-d}\prod_{i=1}^d F_{2B}(R y_{j,i}-z_i).
\]
These sum to one. For $|m|_\infty\le B$ the conditional mean of
$e^{2\pi i m\cdot z_j}$ is $c_m e^{2\pi i Rm\cdot y_j}$, where
$c_m=\prod_i(1-|m_i|/(2B))\ge2^{-d}$. Indeed the grid sum retains
only frequencies congruent to $m_i$ modulo $4B$, hence only $m_i$
in the kernel support. Taking $m=0$ proves normalization.

Use the statistic
\[
 4A^2 R^d s_1s_2\,\operatorname{Re}\left[
 \mathrm i^\omega\sum_{m:\,|r+Rm|_\infty\le K}
 c_m^{-2} e^{2\pi i m\cdot(z_1-z_2)}\right].
\]
Put $t=2\pi r\cdot(y_1-y_2)$ and $v=2\pi Rm\cdot(y_1-y_2)$.
Phase averaging the two cosines gives $\cos(t-\omega\pi/2)/2$.
Grid averaging cancels $c_m^{-2}$ and gives $\cos(v+\omega\pi/2)$.
Including the factor four and averaging $\omega$ gives
$\cos t\cos v-\sin t\sin v=\cos(t+v)$. Averaging $r$ cancels $R^d$.
Now \eqref{signed} gives the desired conditional mean.

Given field and settings, the grid points are independent uniform
by terminal uniformity. The sign product squares to one. Orthogonality
on the grid for the distinct $m$ bounds the second moment by
$CR^{2d}B^d\le C(K^d+K^{2d}/L)$, since $B^d\asymp\min(K^d,L)$.
For smaller $L$ choose one uniform frequency in the cube and a common
uniform phase. Use only the signs with this frequency and $\omega=0$.
Multiply their product by $2A^2(2K+1)^d$. Phase averaging gives the
same required mean, and the second moment is $O(K^{2d})$, sufficient
since $L<2\cdot4^d$. Apply \eqref{dyeid} to the sample average.
Taking $K\asymp\min(n^{1/(8+d)},(nL)^{1/(8+2d)})$ makes both
$K^{d/2}/\sqrt n$ and $K^d/\sqrt{nL}$ at most $CK^{-4}$.

\subsection{Why separate tests lose information}
The exact endpoint lower bound still applies. For the second bound
use the pulse ensembles \eqref{pulse}. Fix the settings. We show that
the chi-square divergence between report laws for one draw is at most
\begin{equation}\label{separate}
 C_b L K^{-8-2d}.
\end{equation}
In the expansion of $P_0-P_1$ from Section~\ref{trials}, fix a subset
of at least two residual factors. Use one such particle as the row
variable and all remaining particles as the column variable. The
contribution defines an integral operator between the corresponding
$L^2$ spaces with volume measure. Before averaging over $q$ its kernel
has norm in $L^2$ at most $C_b h^2$. The operators for distinct $q$
have orthogonal ranges, and so do their adjoints. Indeed on each side
we can translate the endpoints of a residual particle, which gives only
nonzero multiples of $q$ as translation frequencies. Thus the sum acts
on orthogonal input subspaces with orthogonal outputs. Its operator
norm is at most the largest individual norm by Pythagoras. The averaged
operator $K_*$ therefore has norm at most $C_b h^2/|\mathcal Q|$.

For a local detector with response probabilities $p_a(z)$ at endpoint
pair $z$, put $w_a=\int p_a(z)\,dz$ and discard zero weights. The map
\[
 Uf(a)=w_a^{-1/2}\int f(z)p_a(z)\,dz
\]
is a contraction into Euclidean space by Cauchy--Schwarz and
$\sum_a p_a=1$. The product detector on the other particles gives
another contraction $V$ with product weights. The contribution to
report differences divided by the square root of the product of all
weights is the matrix $UK_*V^*$. It has at most $L$ rows, so the sum
of squared entries is at most $L\|K_*\|_{\rm op}^2$. This sum does not
depend on how the label array is ordered. Sum the arrays over subsets
by the triangle inequality. The denominator probability for each tuple
is at least $c_T^b$ times its product weight by \eqref{pulsebounds}.
This proves \eqref{separate} since $h=K^{-2}$ and $|\mathcal Q|\ge cK^d$.

Even for adaptive settings, the likelihood ratio of the record is
the product of the conditional report ratios. The setting rules cancel
given the history. Under the denominator law each new ratio has
conditional second moment at most $1+C_b LK^{-8-2d}$ by \eqref{separate}.
Iterating conditional expectation raises this bound to the $n$th power.
Choose $K=\lceil A_0(nL)^{1/(8+2d)}\rceil$ with $A_0$ sufficiently
large. Total variation is then at most $1/2$. The same $cK^{-4}$
target separation proves the remaining bound in Theorem~\ref{binary}.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research
system operated by Nth Research Collective. Beyond assisted with the
literature search, the development of the proofs, and the
text. The author accepts full responsibility for all mathematical claims
and proofs. This preprint has not been peer reviewed.

\end{document}